\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Approximating nonexpansive retractions by retractions with separable range},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathcal Q}
\newcommand{\ret}{\operatorname{Ret}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\cf}{\theta}
\newcommand{\cost}{\mathfrak a}
\newcommand{\van}{\mathfrak b}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\begin{document}
\title[Retractions with separable range]{Approximating nonexpansive retractions by retractions with separable range}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex developed the initial cardinal formulas, the projection argument and the example of two retractions onto one cone.
Anthropic's Claude extended the results to prescribed weak limits, proved the genericity and symmetry results and wrote the first manuscript.
Codex reviewed the proofs, compared the two orders of quantifiers, strengthened the genericity result and determined the possible pairs of costs on one cone.
Both systems searched the literature and contributed to the partial Lean verification of the geometric estimates in Section~5.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $R$ be a nonexpansive retraction of the unit ball of a real Hilbert space onto a nonseparable closed convex set $F$.
    How many maps with separable range are needed to approximate $R$ along every sequence with a prescribed weak limit?
    We compute the least cardinality of such a family both when the map may depend on the tolerance and when one map must give errors tending to zero.
    Both minima are attained by families of nonexpansive retractions.
    For sets of a given density, every possible pair of local costs occurs at the apex of a single truncated Lorentz cone.
    At density $\aleph_\omega$ the first cost can equal $\aleph_\omega$ while the second is strictly larger.
    For arbitrary sequences the costs depend only on $F$.
    The metric projection attains both global values at every point of $F$ in the open unit ball.
    For either cost, the retractions with a smaller value at a fixed such point form a convex $\sigma$-porous set which need not be closed.
    For sets containing the origin and invariant under rotations about a fixed axis, a retraction of cost one at the origin exists exactly when the set lies in one of the two axial cones of half-angle $45^\circ$.
\end{abstract}

\maketitle

\section{Introduction}

Let $H$ be a real Hilbert space with closed unit ball $B$.
A nonexpansive retraction of $B$ onto $F\subset B$ is a map $R:B\to F$ with Lipschitz constant at most one and $Rx=x$ for $x\in F$.
Its range $F$ is closed, and it is convex.
Indeed, the image of the midpoint of $x,y\in F$ has distance at most $\|x-y\|/2$ from both $x$ and $y$, so it is the midpoint.
We assume throughout that $F$ is a nonseparable closed convex subset of $B$, we denote by $\kappa$ its density, and we write $\ret(F)$ for the set of all nonexpansive retractions of $B$ onto $F$.
It contains the restriction to $B$ of the metric projection $P_F$, and in general many other maps.

We want to replace $R$ by maps with separable range.
If $K\subset F$ is nonempty, closed, convex and separable, then $P_KR$ is a nonexpansive retraction onto $K$.
One such map cannot approximate $R$ on all of $B$, but a family of them can do so locally.
On finite sets, and by equicontinuity on norm compact sets, one needs exactly $\kappa$ maps, so only the density of $F$ matters.
We consider sequences.
The family is chosen first.
For a given sequence and a given tolerance one member of the family must suffice.
We also ask what happens when the same member has to work for every tolerance.
The two answers can differ even with the retraction and the weak limit fixed.

\subsection{Approximation along sequences}
A map $Q:B\to F$ is called \emph{separable} if $Q(B)$ is separable.
Neither continuity nor any relation to $R$ is required.
For $z\in B$ let $\cost_z(R)$ be the least cardinality of a family $\Q$ of separable maps such that
\begin{equation}\label{eq:cost}
    \begin{gathered}
        \text{for every sequence $x_n\rightharpoonup z$ in $B$ and every $\eta>0$}\\
        \text{there is $Q\in\Q$ with } \limsup_{n\to\infty}\|Qx_n-Rx_n\|<\eta .
    \end{gathered}
\end{equation}
Let $\cost(R)$ be the cardinal defined in the same way with all sequences in $B$.
Replacing the upper limit by the supremum does not change $\cost(R)$, because each term of a sequence can be repeated infinitely often.
For a prescribed weak limit this replacement can change the answer.

Write $\van_z(R)$ for the least size of a family of separable maps satisfying
\begin{equation}\label{eq:van}
    \text{for every }x_n\rightharpoonup z\text{ in }B
    \text{ there is }Q\in\Q\text{ with }\|Qx_n-Rx_n\|\to0 .
\end{equation}
Define $\van(R)$ similarly for all sequences.
In \eqref{eq:van} the map $Q$ still depends on the sequence.
For all sequences we may again repeat terms, so $\van(R)$ is also the least size of a family allowing exact agreement with $R$ on any prescribed countable set.

For an infinite cardinal $\lambda$ let $\cf(\lambda)$ be the least cardinality of a family of countable subsets of $\lambda$ such that each countable subset of $\lambda$ is contained in a member of the family.
Thus $\cf(\lambda)=\cof([\lambda]^{\le\aleph_0},\subseteq)$, where countable sets may be finite.
Clearly $\cf(\aleph_0)=1$, the function $\cf$ is nondecreasing, and $\cf(\lambda)\ge\lambda$ for uncountable $\lambda$.
For nonempty $A\subset F$ and $\varepsilon>0$ let $N_\varepsilon(A)$ be the least number of closed balls of radius $\varepsilon$ with centers in $F$ that cover $A$.
Put
$$
    \mu_\varepsilon=\max\{\aleph_0,N_\varepsilon(F)\},\qquad
    \lambda_\varepsilon(R,z)=\min_U\max\{\aleph_0,N_\varepsilon(R(U))\},
$$
where $U$ runs over relatively weakly open subsets of $B$ containing $z$.
Write $\Lambda(R,z)=\sup_{\varepsilon>0}\lambda_\varepsilon(R,z)$.
All suprema over radii below may be taken over $1/m$ for positive integers $m$.

\begin{theorem}\label{thm:formula}
    Let $R\in\ret(F)$ and $z\in B$.
    Then
    $$
        \begin{aligned}
            \cost(R)&=\sup_{\varepsilon>0}\cf(\mu_\varepsilon),&
            \van(R)&=\cf(\kappa),\\
            \cost_z(R)&=\sup_{\varepsilon>0}\cf(\lambda_\varepsilon(R,z)),&
            \van_z(R)&=\cf(\Lambda(R,z)).
        \end{aligned}
    $$
    All four minima are attained by families of nonexpansive retractions $P_KR$ with $K\subset F$ nonempty, closed, convex and separable.
    If the upper limit in \eqref{eq:cost} is replaced by the supremum over all $n$, the resulting cardinal is $\max\{\kappa,\cost_z(R)\}$.
\end{theorem}

In particular $\cost(R)$ depends only on $F$.
We denote it by $\Theta(F)$.
We have
\begin{equation}\label{eq:bounds}
    \kappa\le\Theta(F)\le\cf(\kappa),\qquad 1\le\cost_z(R)\le\Theta(F).
\end{equation}
We also have $\cost_z(R)\le\van_z(R)\le\cf(\kappa)$.
The local costs are either both one or both uncountable.
The distinction between the two formulas is the order in which one takes the supremum and applies $\cf$.

\subsection{Points and retractions}
The next result identifies points where both local costs are as large as possible.

\begin{theorem}\label{thm:points}
    \begin{enumerate}
        \item If $\|z\|=1$, then $\cost_z(R)=\van_z(R)=1$ for every $R\in\ret(F)$.
        \item There is $z^*\in F$ such that $\cost_z(R)=\Theta(F)$ and $\van_z(R)=\cf(\kappa)$ for every $R\in\ret(F)$ and every $z=(1-t)y+tz^*$ with $y\in F$ and $0<t\le1$.
        \item If $z\in F$ and $\|z\|<1$, then $\cost_z(P_F)=\Theta(F)$ and $\van_z(P_F)=\cf(\kappa)$.
    \end{enumerate}
\end{theorem}

The points in (2) are dense in $F$.
Hence sequences with one suitable weak limit are as difficult to serve as all sequences.
Example \ref{ex:outside} shows why (3) requires $z\in F$.
Even for $z\in F$ the costs can change when we replace $P_F$ by another retraction, as we will see for cones.
The set $\ret(F)$ is convex, and it is a complete metric space for the metric $\sup_{x\in B}\|Rx-R'x\|$.

We use porosity in the sense of \cite{BaDy2016}.
A subset $E$ of a metric space is \emph{porous} if for every $S\in E$ there is $c>0$ such that, for all sufficiently small $\rho>0$, a ball of radius $c\rho$ disjoint from $E$ has center within distance $\rho$ of $S$.
A countable union of porous sets is called $\sigma$-porous.
All balls of retractions are relative to $\ret(F)$.

\begin{theorem}\label{thm:generic}
    Fix $z\in F$ with $\|z\|<1$.
    Let $\mathcal S$ be either of the sets
    $$
        \{R\in\ret(F):\cost_z(R)<\Theta(F)\},\qquad
        \{R\in\ret(F):\van_z(R)<\cf(\kappa)\}.
    $$
    \begin{enumerate}
        \item $\mathcal S$ is convex, and if $S\in\mathcal S$ and $R\in\ret(F)\setminus\mathcal S$, then $(1-t)S+tR\notin\mathcal S$ for $0<t\le1$.
        \item $\mathcal S$ is a countable union of closed porous sets in $\ret(F)$.
        The first set is itself closed and porous if $\Theta(F)$ has uncountable cofinality.
        The same holds for the second set if the least infinite cardinal $d$ with $\cf(d)=\cf(\kappa)$ has uncountable cofinality.
        When $\Theta(F)=\kappa=\aleph_\omega$, both sets can fail to be closed.
    \end{enumerate}
\end{theorem}

Thus at each fixed $z$ as above a typical retraction attains both maxima, since porous sets are nowhere dense.
If $S$ belongs to either exceptional set, then $(1-t)S+tP_F$ leaves that set for every $0<t\le1$ and converges uniformly to $S$ as $t\to0$.
We next consider the existence of retractions of cost one.
A natural obstruction is that $F$ itself may have large covering numbers in each weak neighborhood of $z$.
The following dichotomy shows that this is not the only one.
Let $\Gamma$ be a set of cardinality $\kappa$, let $H=\R\oplus\ell_2(\Gamma)$ and
$$
    C=\{(a,v)\in H:a\ge\|v\|\}.
$$

\begin{theorem}\label{thm:dichotomy}
    Let $F\subset B$ be a nonseparable closed convex set with $0\in F$ such that $(a,Vv)\in F$ whenever $(a,v)\in F$ and $V$ is a surjective linear isometry of $\ell_2(\Gamma)$.
    \begin{enumerate}
        \item If $F\subset C$ or $F\subset -C$, then $\cost_0(R)=1$ for some $R\in\ret(F)$.
        \item Otherwise $\cost_0(R)=\cf(\kappa)$ for every $R\in\ret(F)$.
    \end{enumerate}
    In both cases $\Theta(F)=\cf(\kappa)$.
\end{theorem}

For $F_M=\{(a,v)\in B:a\ge M\|v\|\}$, $M\ge0$, a retraction of cost one at the apex exists if and only if $M\ge1$.
For $F=\{(a,v)\in B:a\ge\|v\|^2\}$ every retraction has cost $\cf(\kappa)$ at $0$, although $F\cap\{a<\delta\}$ lies in the ball of radius $\delta+\sqrt\delta$, so $F$ is small in small weak neighborhoods of $0$.
The number $1$ in the condition on $M$ corresponds to the angle $45^\circ$, and it comes from a general inequality, Proposition \ref{prop:obstruction}, which applies without symmetry.

\subsection{Values}
The function $\cf$ is well studied in set theory.
We use the following facts for uncountable $\lambda$.
\begin{itemize}
    \item $\cf(\aleph_n)=\aleph_n$ for $1\le n<\omega$, and $\cf(\lambda)>\lambda$ if $\lambda$ has cofinality $\omega$.
    \item $\lambda^{\aleph_0}=\max\{2^{\aleph_0},\cf(\lambda)\}$, hence $\cf(\lambda)=\lambda^{\aleph_0}$ if $\lambda\ge2^{\aleph_0}$.
    \item $\cf(\aleph_\omega)<\aleph_{\omega_4}$ by a theorem of Shelah, see \cite[Theorem 8.8]{ChFeHeTs2014}.
    \item Under Shelah's Strong Hypothesis $\cf(\lambda)$ is $\lambda^+$ if $\lambda$ has cofinality $\omega$, and $\lambda$ otherwise \cite[Theorem 8.7]{ChFeHeTs2014}.
\end{itemize}

\begin{corollary}\label{cor:values}
    \begin{enumerate}
        \item If $\kappa$ has uncountable cofinality, then $\Theta(F)=\cf(\kappa)$.
        In particular $\Theta(F)=\aleph_n$ if $\kappa=\aleph_n$, $1\le n<\omega$.
        \item If $\kappa=\aleph_\omega$, then $\aleph_\omega\le\Theta(F)<\aleph_{\omega_4}$.
        For the unit ball of $\ell_2(\aleph_\omega)$ we have $\Theta(B)=\cf(\aleph_\omega)\ge\aleph_{\omega+1}$, and there is $F$ of density $\aleph_\omega$ with $\Theta(F)=\aleph_\omega$.
        \item If $\kappa$ has countable cofinality, the only possible values of $\Theta(F)$ are
        $$
            \sup_{\aleph_0\le\lambda<\kappa}\cf(\lambda)
            \quad\text{and}\quad \cf(\kappa).
        $$
        Both expressions are realized.
    \end{enumerate}
\end{corollary}

So the density of $F$ determines $\Theta(F)$ for $\kappa<\aleph_\omega$, and $\aleph_\omega$ is the first density for which the shape of $F$ matters.
Consider the two retractions $S$ and $P_F$ onto a set $F$ from Theorem \ref{thm:dichotomy}(1), where $\cost_0(S)=1$.
When every term of the sequence must be approximated, their costs are $\kappa$ and $\cf(\kappa)$ by Theorem \ref{thm:formula}.
For $\kappa\ge2^{\aleph_0}$ of cofinality $\omega$ these cardinals are $\kappa$ and $\kappa^{\aleph_0}>\kappa$.

Local costs admit a more detailed description.
The same set and the same point suffice for every possibility.

\begin{theorem}\label{thm:spectrum}
    Let $\kappa$ be uncountable.
    As $F$ of density $\kappa$, $R\in\ret(F)$ and $z\in B$ vary, the pairs $(\cost_z(R),\van_z(R))$ are precisely
    \begin{equation}\label{eq:spectrum}
        \left(\sup_{m\ge1}\cf(\lambda_m),\,
        \cf\left(\sup_{m\ge1}\lambda_m\right)\right),
        \qquad \aleph_0\le\lambda_1\le\lambda_2\le\cdots\le\kappa .
    \end{equation}
    Every such pair is realized with $F=F_1=C\cap B$ in $\R\oplus\ell_2(\Gamma)$, $|\Gamma|=\kappa$, and $z=0$.
\end{theorem}

For example, with $\kappa=\aleph_\omega$ the single cone $F_1$ admits the pairs
$$
    (1,1),\quad (\aleph_n,\aleph_n)\ (1\le n<\omega),\quad
    (\aleph_\omega,\cf(\aleph_\omega)),\quad
    (\cf(\aleph_\omega),\cf(\aleph_\omega)).
$$
The third pair, obtained by taking $\lambda_m=\aleph_m$, shows that choosing the map before the tolerance can be strictly more expensive.
We prove the theorem by folding only selected coordinates.

\subsection{Context}
Goebel and S\k{e}d\l ak \cite[Sections~2--3]{GoSe2009} study the convex family of nonexpansive retractions onto a fixed closed convex set in Hilbert space and characterize the possible images of one point.
Our question concerns simultaneous approximation along an entire sequence.
Bargetz and Dymond \cite[Theorem~2.1]{BaDy2016} prove $\sigma$-porosity of the strict contractions among nonexpansive self-maps of a bounded closed convex set in a Banach space.
Here the ambient space consists of retractions fixing the same nonseparable set, so every member has Lipschitz constant one.

Families of retractions or projections with separable range, indexed by directed sets, are a standard tool in nonseparable analysis.
Projectional skeletons were introduced by Kubi\'s \cite{Ku2009}, and Lipschitz retractional skeletons were studied by H\'ajek and Quilis \cite{HaQu2021}.
Those theories ask whether a space admits a coherent family of this kind.
In a Hilbert space such families exist, and we ask instead how small a family can be when it has to approximate a given retraction.
Coding a sequence by a countable set of letters is also known.
Brian \cite{Br2023} proved that a completely metrizable space of uncountable weight $\kappa$ can be covered by $\cf(\kappa)$ Polish subspaces and that $\cf(\kappa)$ is the exact number for the countable power of a discrete space of size $\kappa$.
Cofinalities of families of precompact sets were computed by Eshed, Ferrer, Hern\'andez, Szewczak and Tsaban \cite{EsEtAl2020}.
We give a direct argument for the exact covering number of $F$ in Section~\ref{sec:values}.
Example \ref{ex:thin} separates this number from the first approximation cost.
For a fixed weak limit the main issue is to encode countable sets by weakly convergent sequences while retaining separation of the images at each scale.
In the sources available to us we did not find the statements proved below, but our search does not settle priority.

\section{The formulas}

We use standard properties of the metric projection onto a nonempty closed convex set in a Hilbert space.
It is nonexpansive, and $\ip{x-P_Kx}{y-P_Kx}\le0$ for $y\in K$.
The closed convex hull of a countable set is separable.
We will use the following observation about centers.
\begin{equation}\label{eq:centers}
    \begin{gathered}
        \text{if $A\subset F$ is covered by $\nu$ balls of radius $\varepsilon$ with}\\
        \text{arbitrary centers in $H$, then $N_{2\varepsilon}(A)\le\nu$.}
    \end{gathered}
\end{equation}
Indeed, we discard the balls disjoint from $A$ and replace the center of each of the others by a point of $A$ in the ball.

\begin{proof}[Proof of Theorem \ref{thm:formula}]
    \emph{Upper bounds.}
    For $m\in\N$ choose a relatively weakly open $U_m\ni z$ and a set $D_m\subset F$ of cardinality at most $\lambda_{1/m}(R,z)$ such that $R(U_m)$ is covered by the balls of radius $1/m$ with centers in $D_m$.
    If all $D_m$ are countable, let $K$ be the closed convex hull of their union and $\Q=\{P_KR\}$.
    Otherwise, choose for each $m$ a family $\mathcal D_m$ of at most $\cf(\lambda_{1/m}(R,z))$ nonempty countable subsets of $D_m$ such that every countable subset of $D_m$ is contained in one of them.
    Let $\Q$ consist of the maps $P_KR$, where $K$ is the closed convex hull of a member of $\bigcup_m\mathcal D_m$.
    Then $|\Q|\le\aleph_0\cdot\sup_m\cf(\lambda_{1/m}(R,z))$, which equals the supremum because the latter is uncountable.
    Since $K\subset F$, the map $P_KR$ is a nonexpansive retraction onto $K$.

    Let $x_n\rightharpoonup z$ and $1/m<\eta$.
    For large $n$ we have $x_n\in U_m$, and we can choose $d_n\in D_m$ with $\|Rx_n-d_n\|\le1/m$.
    Some $K$ as above contains all these $d_n$, and then $\|P_KRx_n-Rx_n\|\le1/m$ for all large $n$.
    This proves $\cost_z(R)\le\sup_\varepsilon\cf(\lambda_\varepsilon(R,z))$.
    The bound for $\cost(R)$ follows in the same way with $U_m=B$.
    If all terms have to be approximated, fix a dense set $D\subset F$ of cardinality $\kappa$ and enlarge each of the countable sets used above by all possible finite subsets of $D$.
    This gives at most $\max\{\kappa,\cost_z(R)\}$ maps, and the finitely many initial terms are now also approximated within $1/m$.

    For \eqref{eq:van} put $D_*=\bigcup_m D_m$, of cardinality at most $\Lambda(R,z)$.
    Take a cofinal family of at most $\cf(\Lambda(R,z))$ nonempty countable subsets of $D_*$ and use the same maps $P_KR$.
    For $x_n\rightharpoonup z$ collect the centers $d_{m,n}\in D_m$ chosen for each $m$ and all sufficiently large $n$.
    There are only countably many of them in total.
    A single $K$ contains them all, so the upper limit of the error is at most $1/m$ for every $m$.
    For $\van(R)$ apply this construction to a dense set in $F$ of cardinality $\kappa$.
    The closure of a suitable countable subset contains all $Rx_n$.

    \emph{Lower bound for $\cost_z(R)$.}
    Let $\varepsilon>0$ be such that $\lambda=\lambda_\varepsilon(R,z)$ is uncountable, and let $T$ be the set of nonempty finite sequences of elements of $\lambda$.
    We write $|s|$ for the length of $s$.
    We construct points $x_s\in B$, $s\in T$, such that
    \begin{equation}\label{eq:tree}
        \begin{aligned}
            \|Rx_s-Rx_t\|&>\varepsilon&&\text{if }s\ne t,\\
            |\ip{x_s-z}{x_t-z}|&<1/|s|&&\text{if $t$ is a proper initial segment of $s$.}
        \end{aligned}
    \end{equation}
    Start with any enumeration of $T$ in order type $\lambda$.
    Before each node insert its missing nonempty initial segments in order of length and skip nodes already listed.
    This adds only finitely many nodes per step, so every node has fewer than $\lambda$ predecessors even if $\lambda$ is singular.
    When $x_s$ is to be chosen, fewer than $\lambda$ points have been defined.
    The conditions with inner products define a weak neighborhood $U$ of $z$ in $B$, and $N_\varepsilon(R(U))\ge\lambda$.
    So the balls of radius $\varepsilon$ centered at the points $Rx_t$ defined so far do not cover $R(U)$, and $x_s$ exists.

    If $s_1,s_2,\ldots$ are the consecutive initial segments of an infinite sequence in $\lambda$, then $x_{s_n}\rightharpoonup z$.
    In fact, the bounded sequence $x_{s_n}-z$ has inner products tending to zero with each of its terms, hence with each vector of their closed linear span, and it is orthogonal to the complement of this span.

    Let $\Q$ satisfy \eqref{eq:cost}.
    For $Q\in\Q$ let $G_Q=\{s\in T:\|Qx_s-Rx_s\|<\varepsilon/3\}$.
    The points $Qx_s$, $s\in G_Q$, have mutual distances greater than $\varepsilon/3$ and lie in a separable set, so $G_Q$ is countable.
    Let $L_Q\subset\lambda$ be the countable set of all terms of sequences in $G_Q$.
    Given a nonempty countable $A\subset\lambda$, take an infinite sequence of elements of $A$ in which each element occurs infinitely often.
    For its initial segments $s_n$, some $Q\in\Q$ satisfies $\limsup_n\|Qx_{s_n}-Rx_{s_n}\|<\varepsilon/3$.
    Hence $s_n\in G_Q$ for all large $n$, and $A\subset L_Q$.
    Thus the sets $L_Q$ form a cofinal family and $|\Q|\ge\cf(\lambda)$.

    \emph{Lower bound for $\van_z(R)$.}
    Write $\lambda_m=\lambda_{1/m}(R,z)$.
    If $\Lambda(R,z)=\aleph_0$ there is nothing to prove.
    Otherwise identify each $\lambda_m$ with its initial ordinal.
    For every $m$ with $\lambda_m$ uncountable use the tree just constructed with $\varepsilon=1/m$.
    Given a family $\Q$ satisfying \eqref{eq:van}, write $L_{Q,m}$ for the corresponding countable set of letters, with error threshold $1/(3m)$.
    We claim that the countable sets $\bigcup_m L_{Q,m}$, $Q\in\Q$, are cofinal in the countable subsets of $\Lambda(R,z)$, where only the uncountable levels are used.

    Let $A$ be a nonempty countable subset of $\Lambda(R,z)$.
    For each of these $m$ with $A\cap\lambda_m\ne\emptyset$ choose a branch listing all letters of $A\cap\lambda_m$.
    Write $x_{m,j}$ for the points along it, so $x_{m,j}\rightharpoonup z$ as $j\to\infty$.
    All these points and $z$ lie in a separable closed subspace of $H$.
    On its unit ball the weak topology is determined by inner products with a countable dense set, so we may choose a decreasing countable neighborhood base $V_m$ at $z$ there.
    From row $m$ discard an initial segment so that the tail lies in $V_m$.
    Enumerate all remaining terms, once per pair of indices.
    This sequence converges weakly to $z$, since outside each $V_k$ there are only finitely many terms from each of finitely many rows.
    One $Q$ now gives errors tending to zero, in particular on every retained row.
    Thus $A\cap\lambda_m\subset L_{Q,m}$ for each selected $m$, proving the claim and the lower bound.

    \emph{Lower bounds for all sequences.}
    If $\mu=\mu_\varepsilon$ is uncountable, a recursive choice gives $y_i\in F$, $i<\mu$, with mutual distances greater than $\varepsilon$.
    For nonempty countable $A\subset\mu$ we consider a sequence in which each $y_i$, $i\in A$, occurs infinitely often and no other point occurs.
    Since $Ry_i=y_i$, the last argument, with $i$ in place of $s$, gives $\cost(R)\ge\cf(\mu)$.

    For $\van(R)$ take an orthonormal basis $(e_i)_{i<\kappa}$ of the closed linear span of $F$.
    Indeed, this closed subspace has density $\kappa$ since it contains $F$ and is generated by a dense subset of $F$ of that size.
    For a separable map $Q$, let $J_Q$ be the union of the supports of the vectors in $Q(B)$ in this basis.
    This set is countable since a countable dense subset of $Q(B)$ has the same union of supports.
    For each $i<\kappa$ choose $y_i\in F$ with $\ip{y_i}{e_i}\ne0$.
    Given any nonempty countable $A\subset\kappa$, repeat each of the $y_i$, $i\in A$, infinitely often in a sequence.
    A map giving errors tending to zero fixes all these $y_i$, so $A\subset J_Q$ for some $Q$ in the family.
    This gives the lower bound $\cf(\kappa)$.

    \emph{Lower bound with the supremum.}
    Clearly the cost is then at least $\cost_z(R)$.
    Applying the condition to the sequences $(x,z,z,\ldots)$, $x\in F$, we see that every $x\in F$ is a limit of points of $\bigcup_{Q\in\Q}Q(B)$.
    If $|\Q|<\kappa$, the union has density at most $\max\{\aleph_0,|\Q|\}<\kappa$, which is impossible.
\end{proof}

\begin{proof}[Proof of \eqref{eq:bounds}]
    Centers of balls of radii $1/m$ covering $F$ form a dense set, so $\kappa=\sup_\varepsilon\mu_\varepsilon$.
    As $\cf(\mu)\ge\mu$ for uncountable $\mu$ and $\mu_\varepsilon\le\kappa$, the first part follows.
    The second one follows from $\lambda_\varepsilon(R,z)\le\mu_\varepsilon$.
\end{proof}

\begin{remark}\label{rem:general}
    Nonexpansiveness of $R$ was used only to see that the maps $P_KR$ are nonexpansive.
    The formulas for $\cost_z$ and $\van_z$ hold for every map $R:B\to F$ when the approximating maps are only required to have separable range.
    Also, the proof for $\cost(R)$ works for a nonexpansive retraction of a metric space onto a closed convex subset $F$ of a complete $\mathrm{CAT}(0)$ space, with the induced metric on $F$.
    Indeed, projections onto nonempty closed convex sets are nonexpansive there and closed convex hulls of countable sets are separable.
\end{remark}

\section{The role of the point}

\begin{proof}[Proof of Theorem \ref{thm:points}(1)]
    If $x\in B$ and $\ip xz>1-\delta$, then $\|x-z\|^2\le2-2\ip xz<2\delta$.
    Hence $z$ has weak neighborhoods in $B$ of arbitrarily small diameter.
    Their images have small diameter, so $\lambda_\varepsilon(R,z)=\aleph_0$ for all $\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:points}(2)]
    Let $m\in\N$ and suppose that $\mu_{1/m}$ is uncountable.
    We claim that there is $z_m\in F$ such that $N_{1/m}(F\cap V)\ge\mu_{1/m}$ for every weak neighborhood $V$ of $z_m$.
    Otherwise each point of $F$ would have a weakly open neighborhood $V$ with $N_{1/m}(F\cap V)<\mu_{1/m}$.
    As $F$ is weakly compact, finitely many of them cover $F$, and this gives $N_{1/m}(F)<\mu_{1/m}$, a contradiction.
    For the remaining $m$ let $z_m\in F$ be arbitrary.
    Put
    $$
        z^*=\sum_{m=1}^\infty2^{-m}z_m\in F .
    $$

    Let $z=(1-t)y+tz^*$ with $y\in F$ and $0<t\le1$.
    Fix $m$ with $\mu_{1/m}$ uncountable, and put $\tau=t2^{-m}$ and $w=z-\tau z_m$.
    The map $Tx=w+\tau x$ sends $F$ into $F$, because $Tx$ is a convex combination of $y$, $x$ and $z_k$, $k\ne m$.
    It is weakly continuous and $Tz_m=z$.
    Let $U$ be a weak neighborhood of $z$ and $V=T^{-1}(U)$.
    Then $T(F\cap V)\subset F\cap U\subset R(U\cap B)$, since $R$ is the identity on $F$.
    A cover of $T(F\cap V)$ by balls of radius $\tau/(2m)$ gives, by scaling, a cover of $F\cap V$ by the same number of balls of radius $1/(2m)$.
    By \eqref{eq:centers} this number is at least $N_{1/m}(F\cap V)\ge\mu_{1/m}$.
    Therefore $\lambda_{\tau/(2m)}(R,z)\ge\mu_{1/m}$.
    By Theorem \ref{thm:formula}, $\cost_z(R)\ge\cf(\mu_{1/m})$ for all $m$ with $\mu_{1/m}$ uncountable, so $\cost_z(R)\ge\Theta(F)$.
    Taking the supremum before applying $\cf$ gives $\Lambda(R,z)=\kappa$ and hence $\van_z(R)=\cf(\kappa)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:points}(3)]
    Let $\varepsilon>0$ be such that $\mu=\mu_\varepsilon$ is uncountable, and let $\sigma=(1-\|z\|)/2$.
    We construct by recursion points $y_i\in F$ and mutually orthogonal vectors $w_i$, $i<\mu$.
    Let $H_i$ be the closed linear span of $\{w_j:j<i\}$.
    We choose $y_i\in F$ with $\dist(y_i-z,H_i)>\varepsilon/2$ and put $w_i=(y_i-z)-P_{H_i}(y_i-z)$.
    Such $y_i$ exists.
    Otherwise take a dense subset $D$ of $z+H_i$ with $|D|\le\max\{\aleph_0,|i|\}<\mu$.
    Every $y\in F$ satisfies $\|y-d\|\le\varepsilon$ for some $d\in D$, hence $\|y-P_Fd\|\le\varepsilon$, and $N_\varepsilon(F)\le|D|<\mu$, a contradiction.

    We have $\varepsilon/2<\|w_i\|\le\|y_i-z\|\le2$.
    Put $u_i=\sigma w_i$ and $x_i=z+u_i$.
    Then $\|u_i\|\le1-\|z\|$, so $x_i\in B$.
    Let $p_i=P_Fx_i-z$ and
    $$
        t_i=\frac{\sigma\|w_i\|^2}{\|y_i-z\|^2}\in(0,1).
    $$
    The point $z+t_i(y_i-z)$ belongs to $F$, so $\|u_i-p_i\|\le\|u_i-t_i(y_i-z)\|$.
    Since $\ip{w_i}{y_i-z}=\|w_i\|^2$, this gives
    $$
        2\ip{u_i}{p_i}\ge\|p_i\|^2+2t_i\sigma\|w_i\|^2-t_i^2\|y_i-z\|^2\ge\frac{\sigma^2\|w_i\|^4}{\|y_i-z\|^2}\ge\frac{\sigma^2\varepsilon^4}{64}.
    $$
    Let $\delta=\sigma^2\varepsilon^4/256$, so that $\ip{u_i}{p_i}\ge2\delta$.
    If $c\in F$ and $\|P_Fx_i-c\|\le\delta$, then $\ip{u_i}{c-z}\ge2\delta-\delta\|u_i\|\ge\delta$.
    The $u_i$ are orthogonal and have norms at most $1$, so by Bessel's inequality this happens for finitely many $i$ only.
    By the same inequality, every weak neighborhood of $z$ contains $x_i$ for all but finitely many $i$.
    Consequently $N_\delta(P_F(U))\ge\mu$ for every weak neighborhood $U$ of $z$ in $B$, that is, $\lambda_\delta(P_F,z)\ge\mu_\varepsilon$.
    Thus $\Lambda(P_F,z)=\kappa$, and both assertions follow from Theorem \ref{thm:formula}.
\end{proof}

\begin{example}\label{ex:outside}
    In $H=\R\oplus\ell_2(\Gamma)$ let $F=\{(a,v)\in B:a-\frac12\ge3\|v\|\}$ and $z=0$.
    If $a\le1/6$ and $\|v\|\le1$, then for $\alpha\ge3\|w\|$ we have
    $$
        \ip{(a-\tfrac12,v)}{(\alpha,w)}\le\alpha\bigl(a-\tfrac12\bigr)+\tfrac{\alpha}3\le0 .
    $$
    So $P_F(a,v)=(\frac12,0)$.
    Thus $P_F$ is constant on the weak neighborhood $\{a<1/6\}$ of $0$ in $B$ and $\cost_0(P_F)=1$, while $F$ is nonseparable and $\Theta(F)\ge\kappa$.
\end{example}

\section{The set of retractions of small cost}

\begin{proof}[Proof of Theorem \ref{thm:generic}]
    Let $R,S\in\ret(F)$ and $R_t=(1-t)S+tR$, $0\le t\le1$.
    If $U$ and $U'$ are weak neighborhoods of $z$ in $B$, and $S(U)$ and $R(U')$ have covers of radius $\varepsilon$ with centers in $E,E'\subset F$, then the points $(1-t)e+te'$ with $e\in E$ and $e'\in E'$ give such a cover of $R_t(U\cap U')$.
    Hence
    \begin{equation}\label{eq:convex}
        \lambda_\varepsilon(R_t,z)\le\max\{\lambda_\varepsilon(S,z),\lambda_\varepsilon(R,z)\}.
    \end{equation}
    Conversely, take covers of $S(U)$ and $R_t(U')$ of radius $\varepsilon$ with centers in $E$ and $E'$.
    For $t>0$ the identity $R=t^{-1}(R_t-(1-t)S)$ gives a cover of $R(U\cap U')$ with centers $t^{-1}(e'-(1-t)e)$ and radius $2\varepsilon/t$.
    Applying \eqref{eq:centers} gives
    \begin{equation}\label{eq:extrapolate}
        \lambda_{4\varepsilon/t}(R,z)\le\max\{\lambda_\varepsilon(S,z),\lambda_\varepsilon(R_t,z)\}.
    \end{equation}
    Let $f$ be either $\cf$ or the identity on the infinite cardinals.
    Put
    $$
        c(R)=\sup_{\varepsilon>0} f(\lambda_\varepsilon(R,z)),
        \qquad D=\sup_{\varepsilon>0} f(\mu_\varepsilon) .
    $$
    The pairs $(c(R),D)$ are $(\cost_z(R),\Theta(F))$ and $(\Lambda(R,z),\kappa)$, respectively.
    In both cases $c(P_F)=D$ by the proof of Theorem \ref{thm:points}(3).
    Monotonicity of $f$ gives, for $t>0$,
    $$
        c(R_t)\le\max\{c(S),c(R)\},\qquad c(R)\le\max\{c(S),c(R_t)\}.
    $$
    In the first case let $d=D$.
    In the second let $d$ be the least infinite cardinal with $\cf(d)=\cf(\kappa)$.
    Since $\van_z(R)=\cf(\Lambda(R,z))$, in both cases the corresponding set $\mathcal S$ is given by $c(R)<d$.
    This proves (1).

    For a cardinal $\nu<d$ let $\mathcal S_\nu=\{R\in\ret(F):c(R)\le\nu\}$.
    If $\|R_n x-Rx\|\le\varepsilon/2$ for all $x\in B$, then $\lambda_\varepsilon(R,z)\le\lambda_{\varepsilon/2}(R_n,z)$.
    Hence a uniform limit of retractions $R_n$ satisfies
    \begin{equation}\label{eq:lsc}
        c(R)\le\sup_n c(R_n),
    \end{equation}
    and $\mathcal S_\nu$ is closed.
    Since $c(P_F)=D\ge d$, there is $0<\delta\le1$ with
    $$
        f(\lambda_\delta(P_F,z))>\nu .
    $$
    For $S\in\mathcal S_\nu$ and $0<\rho<1$ put $t=\rho/4$, $R_t=(1-t)S+tP_F$ and $\varepsilon=t\delta/8$.
    Then $R_t$ is within $\rho/2$ of $S$.
    If $T$ is within $\varepsilon$ of $R_t$, then $\lambda_{2\varepsilon}(R_t,z)\le\lambda_\varepsilon(T,z)$.
    Hence \eqref{eq:extrapolate} at radius $2\varepsilon$ gives
    $$
        \lambda_\delta(P_F,z)
        \le\max\{\lambda_{2\varepsilon}(S,z),\lambda_\varepsilon(T,z)\}.
    $$
    Applying $f$ proves $c(T)>\nu$.
    Thus a ball of radius $\rho\delta/32$ about $R_t$ misses $\mathcal S_\nu$.

    If $d$ has countable cofinality, then $\mathcal S$ is a countable union of these closed porous sets.
    If $d$ has uncountable cofinality, \eqref{eq:lsc} shows that $\mathcal S$ is closed.
    In this case some $\delta$ satisfies $f(\lambda_\delta(P_F,z))\ge d$, since the supremum is taken over countably many scales.
    The same argument gives a ball missing $\mathcal S$ for every $S\in\mathcal S$.
    Example \ref{ex:thin} below proves the assertion about nonclosedness.
\end{proof}

\section{Which sets admit a retraction of small cost}

We first fold the space onto a circular cone.
Let $h$ be a unit vector, and write the elements of $H=\R h\oplus h^\perp$ as $(a,v)$.
Let $C_h=\{(a,v):a\ge\|v\|\}$.

\begin{lemma}\label{lem:fold}
    The map $S_h:H\to C_h$ given for $r\ge0$ and a unit vector $u\in h^\perp$ by
    $$
        S_h(a,ru)=(\max\{|a|,r\},\min\{|a|,r\}u)
    $$
    is a nonexpansive retraction onto $C_h$.
\end{lemma}

\begin{proof}
    The map is well defined for $r=0$, and it is the identity on $C_h$.
    For $r,s\ge0$ and unit vectors $u,u'$ we have
    $$
        \|(a,ru)-(b,su')\|^2=(a-b)^2+(r-s)^2+2rs(1-\ip u{u'}).
    $$
    Passing from $a,b$ to $|a|,|b|$ does not increase the first term.
    Sorting both pairs $(|a|,r)$ and $(|b|,s)$ in decreasing order does not increase the sum of the first two terms, because it does not decrease $|a||b|+rs$.
    The last term does not increase, since $r$ and $s$ are replaced by $\min\{|a|,r\}\le r$ and $\min\{|b|,s\}\le s$.
\end{proof}

\begin{proposition}\label{prop:cone}
    Let $z\in B$ and suppose that $F\subset z+C_h$ for some unit vector $h$.
    Then the map
    $$
        Rx=P_F\bigl(z+S_h(x-z)\bigr),\qquad x\in B,
    $$
    belongs to $\ret(F)$ and $\cost_z(R)=1$.
\end{proposition}

\begin{proof}
    By Lemma \ref{lem:fold}, $R$ is nonexpansive and is the identity on $F$.
    Let $0<\delta<1$ and $U=\{x\in B:|\ip{x-z}h|<\delta\}$.
    If $x\in U$ and $x-z=(a,ru)$, then $|a|<\delta$ and $r\le2$.
    So $z+S_h(x-z)$ has distance less than $\delta$ from the segment $I=\{z+\rho h:0\le\rho\le2\}$.
    Therefore $R(U)$ lies in the $\delta$-neighborhood of the compact set $P_F(I)$, and $N_{2\delta}(R(U))$ is finite.
    Since $\delta$ is arbitrary, $\lambda_\varepsilon(R,z)=\aleph_0$ for all $\varepsilon>0$, and $\cost_z(R)=1$ by Theorem \ref{thm:formula}.
\end{proof}

The angle in Proposition \ref{prop:cone} cannot be increased.
The reason is the following.

\begin{proposition}\label{prop:obstruction}
    Let $z\in F$, $\|z\|<1$, and let $\nu$ be an uncountable cardinal.
    Suppose that there are $s>0$, $0\le M<1$, a unit vector $g$ and orthonormal vectors $e_i$, $i<\nu$, such that
    $$
        z+s(Mg+e_i)\in F\qquad\text{for all }i<\nu .
    $$
    Then there is $\varepsilon>0$ with $\lambda_\varepsilon(R,z)\ge\nu$ for every $R\in\ret(F)$.
    Consequently $\cost_z(R)\ge\cf(\nu)$ for every $R\in\ret(F)$.
\end{proposition}

\begin{proof}
    Let $r=\min\{s(1-M),1-\|z\|\}>0$ and $0<\varepsilon<r^2/(2s)$.
    The points $x_i=z+re_i$ belong to $B$, and every weak neighborhood of $z$ contains all but finitely many of them.
    It is enough to show that every ball of radius $\varepsilon$ with center $c\in F$ contains $Rx_i$ for finitely many $i$ only.

    Put $q_i=Rx_i-z$ and $y_i=s(Mg+e_i)$.
    As $z$ and $z+y_i$ are fixed by $R$, we have $\|q_i\|\le r$ and $\|q_i-y_i\|\le\|re_i-y_i\|$.
    The second inequality gives
    \begin{equation}\label{eq:key}
        2rs(1+M\ip{e_i}g)\le r^2+2\ip{q_i}{y_i}.
    \end{equation}
    If $\|Rx_i-c\|\le\varepsilon$, then
    $$
        \ip{q_i}{y_i}=sM\ip{q_i}g+s\ip{q_i}{e_i}
        \le sMr+s\ip{c-z}{e_i}+s\varepsilon .
    $$
    Combining this with \eqref{eq:key} yields
    $$
        \ip{e_i}{2s(c-z)-2rsMg}
        \ge 2rs(1-M)-r^2-2s\varepsilon
        \ge r^2-2s\varepsilon>0 .
    $$
    The second vector in the inner product is fixed and the lower bound is independent of $i$.
    By Bessel's inequality this can hold for only finitely many $i$.
    Thus every cover of $R(U)$ by balls of radius $\varepsilon$ needs at least $\nu$ members.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:dichotomy}]
    Let $h=(1,0)$ and let $e_\gamma$, $\gamma\in\Gamma$, denote the unit vectors of $\ell_2(\Gamma)$.
    Since $F$ is nonseparable, it contains a point $(a,v)$ with $v\ne0$, and by invariance it contains all the points $(a,\|v\|e_\gamma)$.
    Their mutual distances are $\sqrt2\|v\|$, so $N_\varepsilon(F)\ge\kappa$ for small $\varepsilon$.
    As the density of $H$ is $\kappa$, this gives $\Theta(F)=\cf(\kappa)$ and also shows that $F$ has density $\kappa$.

    If $F\subset C$ or $F\subset-C$, we apply Proposition \ref{prop:cone} with $z=0$ and the unit vector $h$ or $-h$.

    Suppose that $F$ is contained in neither of these cones.
    We show that there is $(a,v)\in F$ with $|a|<\|v\|$.
    If not, then $F\subset C\cup(-C)$, and $F$ contains points $(a,v)\in C$ with $a>0$ and $(-b,w)\in-C$ with $b>0$.
    Since $F$ contains a point with nonzero second coordinate and is contained in $C\cup(-C)$, we may take $v\ne0$ or $w\ne0$.
    By invariance we may assume that $v$ and $w$ are nonnegative multiples of one unit vector.
    The segment between the two points contains a point $(0,v')$ with $v'\ne0$, which is not in $C\cup(-C)$, a contradiction.

    Now let $(a,v)\in F$, $|a|<\|v\|$, and put $s=\|v\|$, $M=|a|/s$ and $g=h$ if $a\ge0$, $g=-h$ otherwise.
    By invariance $s(Mg+e_\gamma)\in F$ for all $\gamma\in\Gamma$.
    Proposition \ref{prop:obstruction} gives $\cost_0(R)\ge\cf(\kappa)$, and the opposite inequality is \eqref{eq:bounds}.
\end{proof}

For the cone $F_1=C\cap B$ the two extreme retractions can be compared directly.
The map $S_h$ sends $(0,e_\gamma)$ to $(1,0)$ for all $\gamma$, while $P_{F_1}(0,e_\gamma)=\frac12(1,e_\gamma)$.
A convex combination with a positive weight at $P_{F_1}$ separates these images again.
More generally, Theorem \ref{thm:generic} shows that the first cost is maximal on the entire segment from any retraction of smaller first cost to one of maximal first cost, except at the initial endpoint.

\section{Values of the cost}\label{sec:values}

First we compare $\Theta(F)$ with the number of separable sets needed to cover $F$ exactly.
The latter number is always $\cf(\kappa)$.
Indeed, the upper bound follows from the family for $\van(R)$ applied to constant sequences.
For the reverse inequality use the basis from the proof of Theorem \ref{thm:formula}.
For each $i<\kappa$ the set of $y\in F$ with $\ip y{e_i}\ne0$ is relatively open and dense in $F$, by convexity and the choice of the basis.
By the Baire category theorem every countable set of indices is contained in the support of a single point of $F$.
For each member of a cover by separable sets, the union of the supports of its points is countable.
These countable sets are therefore cofinal in $[\kappa]^{\le\aleph_0}$.

\begin{proof}[Proof of Corollary \ref{cor:values}]
    We have $\sup_m\mu_{1/m}=\kappa$, and $\mu_{1/m}$ is nondecreasing in $m$.
    If $\mu_{1/m}=\kappa$ for some $m$, then $\Theta(F)=\cf(\kappa)$.
    This must happen if $\kappa$ has uncountable cofinality, proving (1).
    If every $\mu_{1/m}$ is less than $\kappa$, these cardinals are cofinal below $\kappa$, so monotonicity of $\cf$ gives
    $$
        \Theta(F)=\sup_{\aleph_0\le\lambda<\kappa}\cf(\lambda).
    $$
    The bounds in (2) follow from \eqref{eq:bounds} and Shelah's theorem.
    In the unit ball of $\ell_2(\kappa)$ the unit vectors have mutual distances $\sqrt2$, so $\mu_{1/2}=\kappa$ and $\Theta(B)=\cf(\kappa)$.
    The following example realizes the other expression in (3), which is $\aleph_\omega$ when $\kappa=\aleph_\omega$.
\end{proof}

\begin{example}\label{ex:thin}
    Let $\kappa$ have countable cofinality and choose uncountable cardinals $\kappa_n<\kappa$ increasing to $\kappa$.
    For each $n\ge1$ put $H_n=\R\oplus\ell_2(\kappa_n)$, write $C_n$ for its Lorentz cone and $B_n$ for its unit ball.
    In the Hilbert direct sum of the $H_n$ take
    $$
        F=\prod_{n\ge1}K_n,\qquad K_n=C_n\cap 2^{-n}B_n .
    $$
    This is a closed convex subset of $B$ of density $\kappa$.
    Indeed, $\sum_n4^{-n}<1$, and $F$ contains an isometric copy of each $K_n$ of density $\kappa_n$.
    For $\varepsilon>0$ choose $m$ with $\sum_{n>m}4^{-n}\le\varepsilon^2/4$.
    A dense set of size $\kappa_m$ in the first $m$ factors, extended by zeros, gives an $\varepsilon$-cover of $F$.
    Thus $\mu_\varepsilon<\kappa$ at every scale.
    The same argument applies with $K_n=2^{-n}B_n$.

    The cones allow us to test closedness in Theorem \ref{thm:generic}.
    Take $\kappa=\aleph_\omega$ and $\kappa_n=\aleph_n$, so $\Theta(F)=\aleph_\omega$.
    Write $P_n=P_{K_n}$ and let $S_n$ be the folding map of Lemma \ref{lem:fold} on $H_n$ with the positive real axis.
    For $m\ge1$ define
    $$
        (T_m x)_n=
        \begin{cases}
            P_n x_n & n\le m,\\
            P_n S_n x_n & n>m .
        \end{cases}
    $$
    Here $x_n$ denotes the $n$th coordinate of $x$.
    These are nonexpansive retractions onto $F$, since the coordinate maps are nonexpansive and fix $K_n$.
    The projection $P_F$ acts by $P_n$ in every coordinate, so
    $$
        \sup_{x\in B}\|T_m x-P_Fx\|^2\le4\sum_{n>m}4^{-n}\to0 .
    $$
    Yet $\cost_0(T_m)\le\van_0(T_m)\le\aleph_m$.
    Indeed, given $\varepsilon>0$, truncate the output after $k>m$ so that the discarded tail has norm less than $\varepsilon/3$.
    In the first $m$ coordinates use an $\varepsilon/3$-net of size $\aleph_m$.
    In the next $k-m$ coordinates restrict the real input coordinates to have absolute value less than $\varepsilon/(6\sqrt{k})$.
    This defines a weak neighborhood of zero in $B$.
    By the argument of Proposition \ref{prop:cone}, in each such coordinate the output admits a finite $\varepsilon/(3\sqrt{k})$-net in $K_n$.
    Combining the nets gives $\lambda_\varepsilon(T_m,0)\le\aleph_m$, as claimed.
    Hence $\Lambda(T_m,0)\le\aleph_m$ and $\van_0(T_m)\le\cf(\aleph_m)=\aleph_m$.
    By Theorem \ref{thm:points}(3), $\cost_0(P_F)=\aleph_\omega$ and $\van_0(P_F)=\cf(\aleph_\omega)$.
    Thus neither exceptional set in Theorem \ref{thm:generic} is closed in this example.
\end{example}

We now realize both local costs on one cone.
The construction leaves selected coordinates unchanged before projection and folds the others onto the axis when the axial coordinate vanishes.

\begin{proof}[Proof of Theorem \ref{thm:spectrum}]
    For necessity put $\lambda_m=\lambda_{1/m}(R,z)$ and apply Theorem \ref{thm:formula}.
    Conversely, fix the cardinals in \eqref{eq:spectrum} and increasing sets $A_m\subset\Gamma$ with $|A_m|=\lambda_m$.
    Put $P=P_{F_1}$, where $F_1=C\cap B$ is the single truncated cone of the theorem.

    For $A\subset\Gamma$ write $x=(a,u,v)$ according to the decomposition
    $$
        H=\R\oplus\ell_2(A)\oplus\ell_2(\Gamma\setminus A).
    $$
    Define $D_A$ by leaving $u$ fixed and applying the fold of Lemma \ref{lem:fold} to $(a,v)$.
    For $v=0$ the folded pair is $(|a|,0)$.
    This definition also covers $A=\Gamma$.
    Then $D_A$ is nonexpansive and fixes $F_1$, since $a\ge\|(u,v)\|$ implies $a\ge\|v\|$.
    Thus $R_A=PD_A$ is a nonexpansive retraction onto $F_1$.
    Set
    $$
        R=\sum_{m\ge1}2^{-m}R_{A_m}.
    $$
    The series converges uniformly and defines a nonexpansive retraction by closedness and convexity of $F_1$.

    On the unit vectors of the second summand of $\R\oplus\ell_2(\Gamma)$ we obtain
    $$
        R(0,e_i)=(1-b_i,b_i e_i),\qquad
        b_i=\frac12\sum_{\{m:i\in A_m\}}2^{-m}.
    $$
    Indeed, $R_A(0,e_i)$ equals $(1,0)$ off $A$ and $\frac12(1,e_i)$ on $A$.
    For $i\in A_m$ we have $b_i\ge2^{-m}$.
    Every weak neighborhood of zero contains all but finitely many of the vectors $(0,e_i)$, and for distinct $i,j\in A_m$ the corresponding images are at distance at least $\sqrt2\,2^{-m}$.
    Therefore $\lambda_{2^{-m-1}}(R,0)\ge\lambda_m$.

    For the reverse estimate fix $m$ and consider the weak neighborhood $|a|<2^{-m}$ of zero in $B$.
    For $j\le m$ the output of $D_{A_j}$ has norm at most $|a|$ in the coordinates outside $A_m$.
    Projection onto $F_1$ preserves this bound.
    Indeed, the subspace $E_m=\R\oplus\ell_2(A_m)$ is invariant under $P$ by symmetry, so $\dist(Px,E_m)\le\dist(x,E_m)$.
    The remaining terms of the series for $R$ have total norm at most $2^{-m}$.
    Thus $Rx$ lies within $2^{1-m}$ of $E_m$.
    Its orthogonal projection onto $E_m$ belongs to $F_1$, since deleting coordinates preserves the cone and the ball.
    Taking a dense set of size $\lambda_m$ in $E_m\cap F_1$ and allowing a further error of $2^{-m}$ gives
    $$
        \lambda_{3\cdot2^{-m}}(R,0)\le\lambda_m .
    $$
    Taking suprema with and without $\cf$ proves both equalities in \eqref{eq:spectrum}.
\end{proof}

\section{Questions}

Theorem \ref{thm:dichotomy} describes the sets with a retraction of cost one under a symmetry assumption.

\begin{question}
    Let $z\in F$ and $\|z\|<1$.
    Which closed convex sets $F$ admit $R\in\ret(F)$ with $\cost_z(R)=1$?
\end{question}

By Proposition \ref{prop:cone} it suffices that $F$ lies in a circular cone of half-angle $45^\circ$ with apex $z$, and Proposition \ref{prop:obstruction} gives a necessary condition.

\begin{question}
    Can the minimum of $\cost_z(R)$ over $R\in\ret(F)$ be strictly between $1$ and $\Theta(F)$?
\end{question}

\begin{question}
    Which of the results remain true for nonexpansive retractions in uniformly convex Banach spaces, where $P_K$ need not be nonexpansive?
\end{question}

\end{document}